\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,array}
\usepackage{microtype}
\usepackage[a4paper,margin=29mm,top=25mm,bottom=27mm]{geometry}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{topsep=5pt,itemsep=3pt,parsep=0pt,beginpenalty=10000}
\setlist[enumerate]{label=\textup{(\arabic*)},leftmargin=2.2em,labelsep=.5em}
\setlist[itemize]{leftmargin=2.2em,labelsep=.6em}
\microtypesetup{factor=500}
\usepackage{needspace}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{9pt plus 2pt minus 2pt}%
 \setlength{\belowdisplayskip}{9pt plus 2pt minus 2pt}%
 \setlength{\abovedisplayshortskip}{9pt plus 2pt minus 2pt}%
 \setlength{\belowdisplayshortskip}{9pt plus 2pt minus 2pt}}
\makeatletter
\def\thm@space@setup{\thm@preskip=9pt plus 2pt minus 1.5pt
 \thm@postskip=\thm@preskip}
\makeatother
\newenvironment{tablehere}[1][1.15]
 {\par\addvspace{10pt plus 2pt minus 1pt}\noindent\hfil
  \ignorespaces}
 {\par\addvspace{10pt plus 2pt minus 1pt}\noindent\ignorespacesafterend}

\hypersetup{
  pdftitle={Confluence of the lambda calculus with left and right rules for surjective pairing},
  pdfauthor={Maximiliano Onofre Mart\'inez}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\lpc}{\lambda\pi^{lr}}
\newcommand{\cp}[3]{[#1,#2]_{#3}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dead}{\top}
\newcommand{\cf}[1]{#1^{\circ}}
\newcommand{\hz}{h_{0}}
\newcommand{\rd}{\rho}
\newcommand{\red}{\mathrel{\to\mkern-15mu\to}}
\newcommand{\topi}{\to_{\pi}}
\newcommand{\topp}{\to_{p}}
\newcommand{\toc}{\to_{c}}
\newcommand{\redc}{\mathrel{\red_{c}}}
\newcommand{\tol}{\to_{\ell}}
\newcommand{\redl}{\mathrel{\red_{\ell}}}
\newcommand{\eql}{=_{\ell}}
\newcommand{\can}{\hookrightarrow}
\newcommand{\cans}{\mathrel{\hookrightarrow^{*}\mkern-1.5mu}}
\newcommand{\half}{\rightharpoonup}
\newcommand{\pr}{\Rightarrow}
\newcommand{\ppar}[1]{\mathrel{\Rightarrow^{#1}\mkern-1.5mu}}
\newcommand{\walk}{\rightsquigarrow}
\newcommand{\walks}{\mathrel{\rightsquigarrow^{*}\mkern-1.5mu}}
\newcommand{\dw}{\rightsquigarrow_{d}}
\newcommand{\dws}{\rightsquigarrow_{d}^{*}}
\newcommand{\fsym}{\vartriangleright}
\newcommand{\fol}[3]{#2\mathrel{\fsym_{#1}\mkern-1mu}#3}
\newcommand{\sub}[2]{[#1\mkern3mu{\coloneqq}\mkern3mu#2]}
\newcommand{\rul}[1]{\textup{(\textit{#1})}}
\newcommand{\rn}[1]{\text{\rul{#1}}}
\newcommand{\lean}[1]{\nolinkurl{#1}}
\newenvironment{rules}[1][18em]
 {\[\setlength{\arraycolsep}{0pt}%
  \begin{array}{@{}w{l}{3.2em}w{r}{6.2em}w{l}{8.6em}w{l}{#1}@{}}}
 {\end{array}\]\ignorespacesafterend}

\title{Confluence of the lambda calculus with\\ left and right rules for surjective pairing}
\author{Maximiliano Onofre Mart\'inez}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The untyped lambda calculus with surjective pairing is not confluent when the surjectivity axiom is
read as the rule $\pi(\pi_0X)(\pi_1X)\to X$. De Vrijer replaced this rule by two conditional ones:
$\pi(\pi_0X)Y\to X$ if $\pi_1X=Y$, and $\pi Y(\pi_1X)\to X$ if $\pi_0X=Y$, where $=$ is the equality
of the calculus with surjective pairing. He proved confluence up to replacing components of pairs by
equal terms. Klop and de Vrijer asked in 1989 whether the calculus is confluent without this
proviso. We prove that it is. The proof uses de Vrijer's calculus, in which a term may be replaced by
two labelled copies of itself; the main novelty is the way back to ordinary terms. The theorem has been
formalized in Lean~4.
\end{abstract}

\section{Introduction}

Terms are built from variables and three constants $\pi,\pi_0,\pi_1$ by abstraction $\lambda x.M$ and
application $MN$. The pair of $M$ and $N$ is $\pi MN$. Terms are taken up to renaming of bound
variables, $\equiv$ is syntactic identity and $M\sub{x}{N}$ is substitution. The equality $=$ of the lambda
calculus with surjective pairing is the least congruence such that
\[
\begin{aligned}
(\lambda x.M)N&=M\sub{x}{N}, &\qquad \pi_0(\pi MN)&=M,\\
\pi(\pi_0M)(\pi_1M)&=M, &\qquad \pi_1(\pi MN)&=N.
\end{aligned}
\]
Klop~\cite{Klop80} proved that these equations, read as rules from left to right, do not give a confluent
calculus. De Vrijer~\cite[Ch.~I]{dV87} replaced the rule for surjectivity by two conditional ones; see
also~\cite{dV89}. The reduction $\to$ of his calculus $\lpc$ is the closure under contexts of the rules
\begin{rules}[6em]
(\beta) & (\lambda x.M)N &{}\to M\sub{x}{N}, &\\
(\pi_0) & \pi_0(\pi MN) &{}\to M, &\\
(\pi_1) & \pi_1(\pi MN) &{}\to N, &\\
\rn{l} & \pi(\pi_0X)Y &{}\to X & \text{if $\pi_1X=Y$,}\\
\rn{r} & \pi Y(\pi_1X) &{}\to X & \text{if $\pi_0X=Y$,}
\end{rules}
and $\red$ is reduction in zero or more steps. Reduction generates the equality $=$. De Vrijer proved that
equal terms have reducts that coincide up to replacing components of pairs by equal terms. Klop and de
Vrijer~\cite[Section~5, question~(iii)]{KV89} asked whether $\lpc$ is confluent. We prove that it is; we know
of no earlier proof.

\begin{theorem}\label{thm:main}
Any two equal terms have a common reduct in $\lpc$. In particular, $\lpc$ is confluent.
\end{theorem}

The conditions of \rul{l} and \rul{r} are equalities, and this makes a direct proof circular. If $Q=Y$, then
$\pi(\pi_0(\pi PQ))Y$ reduces to $\pi PY$ by $(\pi_0)$ and to $\pi PQ$ by \rul{l}. To join these two terms we need, in general, a common reduct of $Q$ and $Y$, about which we only know that they are equal.

Following de Vrijer, we avoid the circle with a calculus in which $\cp AB\gamma$ keeps two copies of one
term. Every position has a \emph{label}, a word over $\{0,1\}$ that records which projections are waiting around it and in which copy it is. Where the label begins with $0$, only the first
component of a pair counts. The second is \emph{dead}: it matters only up to $=$. Rule \rul{l} is allowed only at such positions, and there $\pi PY$ and
$\pi PQ$ count as the same. Symmetrically, \rul{r} is allowed only where the label begins with $1$. Where the
label is empty neither rule is allowed, but a term may be duplicated; its two copies have the labels $0$ and
$1$, and each of them can use one of the rules. In this calculus any two equal terms have a common reduct $K$.

It remains to return to ordinary terms. Let $I\equiv\lambda x.x$ and take
\[
X\equiv\pi a(Ib),\qquad Y\equiv\pi(Ia)b,\qquad M\equiv\pi(\pi_0X)(\pi_1Y).
\]
Since $X=Y$, rule \rul{l} reduces $M$ to $X$, and rule \rul{r} reduces it to $Y$. In the calculus with copies we
duplicate $M$, use \rul{l} in copy $0$ and \rul{r} in copy $1$, and obtain
\[
K\equiv\cp{\pi a(Ib)}{\pi(Ia)b}{\eps},
\]
where $\eps$ is the empty word. In copy $0$ the component $Ib$ is dead, and in copy $1$ the component $Ia$ is
dead. The live components together form the term $\pi ab$, and this is the term that we read from $K$.

To prove that $M$ reduces to the term read from $K$, we show that $M$ \emph{follows} $K$: head reduction brings $M$ to the shape of $K$, and then the parts of $M$ follow the parts
of $K$. Where $K$ has two copies, $M$ follows both. From copy $0$ we learn
that $M$ reduces to a pair whose first component reduces to $a$, and from copy $1$ that $M$ reduces to a pair whose second
component reduces to $b$. The first pair that $M$ reaches at its head is unique, so these two pairs are the same, and
$M\red\pi ab$. The term read depends only on $K$, so every other term that reduces to $K$ reduces to it as well.

Section~\ref{sec:calc} defines the calculus with copies and states what we need from it, Theorem~\ref{thm:copies} and Lemma~\ref{lem:keepcanon}. Section~\ref{sec:follow} defines ``$Z$ follows $K$'' and proves that it is preserved when
$K$ is reduced. Section~\ref{sec:read} reads a term from $K$ and proves Theorem~\ref{thm:main}. These two sections
are new. They replace the last part of de Vrijer's proof, where the common reduct is translated by keeping first copies, which
determines the result only up to replacing components of pairs by equal terms.
Sections~\ref{sec:cancel}--\ref{sec:embed} prove the two statements of Section~\ref{sec:calc}. They are based on~\cite{dV87}, with two changes: the function part of an application has the empty label, which requires one more cancellation rule, and
confluence is proved with a single parallel step, instead of finite developments.

\section{The calculus with copies}\label{sec:calc}

\subsection*{Pre-terms}
Pre-terms are built like terms, with one more construction: \emph{copies} $\cp AB\gamma$, where the
\emph{index} $\gamma$ is a finite word over $\{0,1\}$. The word \emph{pair} always means a pre-term $\pi PQ$, never
$\cp AB\gamma$.

The two copies are versions of one term, so they have to be equal. To say this, let $\varphi$ erase second copies:
$\varphi(\cp AB\gamma)\equiv\varphi(A)$, and $\varphi$ commutes with the other constructions. For pre-terms, $A=B$
means $\varphi(A)=\varphi(B)$. Since $\varphi$ commutes with substitution, $=$ is still a congruence, closed under
substitution. A pre-term is \emph{coherent} if $A=B$ for each $\cp AB\gamma$ in it. \emph{All pre-terms are assumed to
be coherent.} All the relations defined below preserve coherence and are contained in $=$; this will be used without
mention.

\subsection*{Labels}
A \emph{label} is a finite word over $\{0,1\}$ or the symbol $\dead$. The word tells which projections are waiting around a position, the nearest one first, and then in
which copy we are. Copy $i$ is treated as if $\pi_i$ were waiting around it. The symbol $\dead$ marks the parts that do not count. If a node has label $\delta$, its parts have the following labels.
\begin{tablehere}[1.15]
\begin{tabular}{@{}l@{\qquad}l@{}}
\toprule
Node with label $\delta$ & Labels of its parts\\
\midrule
$\lambda x.A$ & $A$ has $\eps$\\
$\pi_iA$ & $A$ has $i\delta$\\
$\pi PQ$, with $\delta\equiv\eps$ & $P$ and $Q$ have $\eps$\\
$\pi PQ$, with $\delta\equiv0\gamma$ & $P$ has $\gamma$, $Q$ has $\dead$\\
$\pi PQ$, with $\delta\equiv1\gamma$ & $P$ has $\dead$, $Q$ has $\gamma$\\
$\pi P$, not applied to an argument & $P$ has $\eps$\\
$FR$, in all other cases & $F$ and $R$ have $\eps$\\
$\cp AB\gamma$ & $A$ has $\gamma0$, $B$ has $\gamma1$\\
\bottomrule
\end{tabular}
\end{tablehere}
Below $\dead$ every label is $\dead$. A position is \emph{dead} if its label is $\dead$, and \emph{live}
otherwise. For example, in $\pi_0(\pi ab)$ with label $\eps$, the pair has label $0$, $a$ has label $\eps$ and $b$ is
dead. In $\pi_0(\pi_1\cp AB{10})$ with label $\eps$, the copies are at a position with label $10$, and $A$ and $B$ have the labels
$100$ and $101$: projections are added in front, copies at the end.

The $\pi_i$ of $\pi_iA$, the $\pi$ of $\pi A$ and the $\pi P$ of $\pi PQ$ are called \emph{special parts}. They have
no label of their own. A pre-term is \emph{special} if it is $\pi_0$, $\pi_1$, $\pi$ or of the form $\pi P$. So the row
for $FR$ applies exactly when $F$ is not special.

We say ``$A$ in $\delta$'' for the pre-term $A$ considered at a position with label $\delta$. We write
$\gamma\le\delta$ if $\gamma$ is a prefix of $\delta$; moreover $\gamma\le\dead$ for every $\gamma$. To \emph{raise} a
label is to replace it by a larger or equal one. When a term is reduced or substituted, labels are usually raised, and
the next lemma says how this affects the parts.

\begin{lemma}[Labels of the parts]\label{lem:labels}
Raising a label raises the labels below it:
\begin{enumerate}
\item If the label of a node is raised, the labels of its parts are raised.
\item In $FR$, with $F$ special or not, the labels of $R$ and of the parts of $F$ are at least those
they have when $F$ and $R$ are taken in $\eps$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By inspection of the table. For instance, from $\eps$ to $0\gamma$ the label of $P$ in $\pi PQ$ goes from
$\eps$ to $\gamma$ and that of $Q$ from $\eps$ to $\dead$. (2) $R$ taken in $\eps$ has the least label. If
$F\equiv\pi P$, then $P$ is in $\eps$ when $F$ is taken alone. The other cases are (1).
\end{proof}

\subsection*{Equivalence up to dead positions}
We write $A\sim B$ in $\delta$ if $A$ and $B$ coincide except at dead positions, where they are only required to be equal
in the sense of $=$. For example, $\pi a(Ib)\sim\pi ab$ in $0$. In $\dead$, $\sim$ is $=$. This is an equivalence relation. It is
preserved when the label is raised, by contexts and by substitution, and it preserves the shape of everything that is
live. \emph{All steps below are taken up to $\sim$.} In particular, a step inside a dead position is an instance
of~$\sim$.

\subsection*{The rules}
The rules act at live positions that are not special parts. There are three kinds, collected in the following table, where $\delta$ is the label
of the position.
\begin{itemize}
\item \emph{Contraction} $\topi$. These are the rules of $\lpc$, but \rul{l} and \rul{r} are restricted by the label.
\item \emph{Duplication} $\topp$. We write $\toc$ for one step of $\topi$ or $\topp$.
\item \emph{Cancellation} $\can$. It removes copies that are no longer needed: if the label of $\cp{A_0}{A_1}\gamma$ has grown to $\gamma i$ or more, a projection, or another copy around it, has chosen copy $i$.
\end{itemize}
For rule \rul{val}, a \emph{value} is a pre-term of the form $\lambda x.A$, $\pi$, $\pi_0$, $\pi_1$ or $\pi X$; a pair $\pi PQ$ is not a value. The \emph{zero leaf}
$\hz(F)$ is found by taking copy $0$ until no copies are left at the root: $\hz(\cp XY\gamma)\equiv\hz(X)$, and $\hz(F)\equiv F$ for all other $F$.
\begin{tablehere}[1.15]
\begin{tabular}{@{}w{l}{3.2em}@{}w{r}{6.2em}@{}w{l}{8.6em}@{}w{l}{18em}@{}}
\toprule
Rule & \multicolumn{2}{@{}l@{}}{\hspace{.6em}Step} & Condition\\
\midrule
$(\beta)$ & $(\lambda x.A)R$&${}\topi A\sub{x}{R}$\\
$(\pi_i)$ & $\pi_i(\pi P_0P_1)$&${}\topi P_i$\\
\rul{l} & $\pi(\pi_0X)Y$&${}\topi X$ & $\pi_1X=Y$, and $\delta$ begins with $0$\\
\rul{r} & $\pi Y(\pi_1X)$&${}\topi X$ & $\pi_0X=Y$, and $\delta$ begins with $1$\\
\addlinespace
\rul{p} & $A$&${}\topp\cp AA\delta$ & $A$ is not of the form $\cp XY\gamma$\\
\addlinespace
\rul{can} & $\cp{A_0}{A_1}\gamma$&${}\can A_i$ & $\gamma i\le\delta$\\
\rul{val} & $FR$&${}\can VR$ & $F\equiv\cp XY\gamma$ and $V\equiv\hz(F)$ is a value\\
\bottomrule
\end{tabular}
\end{tablehere}
Rule \rul{val} is needed because a function part has label $\eps$, where \rul{can} never applies. For example, $Ia$
reduces to $a$, but if $I$ is duplicated first we get $\cp II\eps a$, which only \rul{val} brings back to $Ia$.

\begin{definition}\label{def:canon}
A pre-term is \emph{canonical} in $\delta$ if every live $\cp XY\gamma$ in it has label exactly $\gamma$ and it has no
live redex of \rul{val}.
\end{definition}

A term, having no copies, is canonical in every label. We write $A\redc B$ if $B$ is obtained from $A$ by zero or more
steps $\toc$ and $\can$, up to $\sim$. We need two facts about the calculus with copies.

\begin{theorem}\label{thm:copies}
If $A$ and $B$ are equal terms, there is a pre-term $K$, canonical in $\eps$, with $A\redc K$ and $B\redc K$ in $\eps$.
\end{theorem}

\begin{lemma}\label{lem:keepcanon}
If $A$ is canonical in $\delta$, $A\toc A'$ in $\delta$, and $A'$ is cancelled in $\delta$ until no step $\can$ is
possible, the result is canonical in $\delta$.
\end{lemma}

The theorem is proved in Section~\ref{sec:embed} and the lemma in Section~\ref{sec:cancel}. The next two sections use
nothing else from Sections~\ref{sec:cancel}--\ref{sec:embed}.

\section{Following a pre-term}\label{sec:follow}

Let $K$ be a pre-term. We want to compare it with an ordinary term $Z$, by reducing $Z$ at its head until it has the
shape of $K$ and then comparing the parts. The relation ``$Z$ follows $K$'' has to satisfy three things: every term
follows itself; if $K$ is reduced, $Z$ still follows it; and where $K$ has two copies, the same $Z$ follows both.

\subsection*{Head walks}
From here on, $Z,T,U$, with or without indices, denote ordinary terms. Walks are defined only between ordinary terms.

A \emph{head walk} $\walk$ reduces a term at its head, guided by a label $\alpha$ that is a word. Its steps in $\alpha$ are the following.
\begin{rules}
(\beta) & (\lambda x.A)R &{}\walk A\sub{x}{R} &\\
(\pi_i) & \pi_i(\pi P_0P_1) &{}\walk P_i &\\
        & \pi_iS &{}\walk\pi_iS' & \text{if $S\walk S'$ in $\eps$}\\
        & FR &{}\walk F'R & \text{if $F\walk F'$ in $0^k$ for some $k\ge0$}\\
\rn{l}  & \pi Z_1Z_2 &{}\walk Y & \text{if $\alpha\equiv0\gamma$, $Z_1\walks\pi_0Y$ in $\gamma$ and $\pi_1Y=Z_2$}\\
\rn{r}  & \pi Z_1Z_2 &{}\walk Y & \text{if $\alpha\equiv1\gamma$, $Z_2\walks\pi_1Y$ in $\gamma$ and $\pi_0Y=Z_1$.}
\end{rules}
We write $\walks$ for zero or more steps in the same label. The label matters only when the term walked is a pair: in $\eps$ a pair does not move. The labels $0^k$ are needed for rule \rul{val}, where we go down the copies $0$ of a
function part.

\begin{lemma}\label{lem:walk}
Head walks have the following properties.
\begin{enumerate}
\item If $Z\walk Z'$, then $Z\red Z'$. In particular $Z=Z'$.
\item If $\alpha\le\delta$ and $\delta$ is a word, a step in $\alpha$ is a step in $\delta$.
\item Steps are closed under substitution.
\item If $S\walks S'$ in $\eps$, then $\pi_iS\walks\pi_iS'$ in every label. If $F\walks F'$ in $0^k$, then
$FR\walks F'R$ in every label.
\item A step in $\alpha$ that is not \rul{l} or \rul{r} at the root is a step in $\eps$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1) in the case \rul{l}: $\pi Z_1Z_2\red\pi(\pi_0Y)Z_2\to Y$, where rule \rul{l} applies because $\pi_1Y=Z_2$. The rest can be
read off the definition, by induction.
\end{proof}

A walk is not deterministic. For example, let $Z_1\equiv\pi_0(Ia)$ and $Z_2\equiv\pi_1a$. In label $0$ the pair $\pi Z_1Z_2$ steps to
$Ia$, but also to $a$, because $Z_1\walk\pi_0a$. Nevertheless, two walks in $\eps$ from the same term cannot end in different pairs. This is
the fact that will allow us to combine what is learned from different copies.

\begin{lemma}[The first pair is unique]\label{lem:unique}
If $Z\walks\pi PQ$ and $Z\walks\pi P'Q'$ in $\eps$, then $\pi PQ\equiv\pi P'Q'$.
\end{lemma}
\begin{proof}
A walk in $\eps$ may contain walks of functions, in labels $0^k$. There we have two kinds of freedom: the number $k$, and the term $Y$
chosen in \rul{l} on the walk of $Z_1$. We remove both. Define a walk $\dw$ with two modes, \emph{quiet} and
\emph{function}. In both modes the contractions $(\beta)$ and $(\pi_i)$ are steps; $\pi_iS\dw\pi_iS'$ if $S\dw S'$ in quiet
mode; and $FR\dw F'R$ if $F\dw F'$ in function mode. In function mode there is one more clause: $\pi Z_1Z_2\dw Y$ if
$\pi_0Y$ is the \emph{first} term of that form with $\pi_1Y=Z_2$ on the $\dw$-walk of $Z_1$ in function mode.

This is an inductive definition: a step of the last kind contains the finite walk from $Z_1$ to $\pi_0Y$, which may have
no steps. The terms $\lambda x.A$, $\pi$, $\pi_i$ and $\pi Z_1$ have no steps, and a pair has none in quiet mode. Hence at
most one clause applies to a term in each mode, and the step is unique, by induction on its derivation. A step in quiet mode is also a step in function mode.
As in Lemma~\ref{lem:walk}(1), $Z\dw Z'$ implies $Z=Z'$.

\emph{Claim. If $Z_1$ reaches $\pi_0Y$ in $n$ steps $\dw$ in function mode and $\pi_1Y=Z_2$, then $\pi Z_1Z_2\dws Y$ in function
mode.} Induction on $n$. Let $\pi_0Y_0$ be the first term on the walk with $\pi_1Y_0=Z_2$. Then $\pi Z_1Z_2\dw Y_0$.
Consider the rest of the walk, from $\pi_0Y_0$ to $\pi_0Y$. If all its steps are below $\pi_0$, then
$Y_0\dws Y$ in quiet mode. Otherwise $Y_0\dws\pi ce$ in quiet mode, then $\pi_0(\pi ce)\dw c$, and $c$
reaches $\pi_0Y$ in fewer than $n$ steps. Moreover $e=\pi_1Y_0=Z_2=\pi_1Y$. By the induction hypothesis,
$\pi ce\dws Y$. So in both cases $Y_0\dws Y$ in function mode.

Now every walk in $0^k$ is a $\dw$-walk in function mode, and every walk in $\eps$ is a $\dw$-walk in quiet mode. This is proved by
induction on walks. If $FR\walk F'R$ comes from $F\walk F'$ in some $0^k$, then $F\dws F'$ in function mode, and $FR\dws F'R$ in both modes. If
$\pi_iS\walk\pi_iS'$ comes from $S\walk S'$ in $\eps$, then $S\dws S'$ in quiet mode. A step \rul{l} in $0^{k+1}$ comes from a walk of
$Z_1$ in $0^k$, which is a $\dw$-walk in function mode, and the claim applies. Rule \rul{r} does not occur in $0^k$.

Thus the two walks of the lemma are $\dw$-walks from $Z$ in quiet mode. Each ends in a pair, which does not move, so they end in
the same one.
\end{proof}

\subsection*{The definition}

\begin{definition}\label{def:follow}
Let $Z$ be a term and $N$ a pre-term. The relation $\fol\alpha ZN$, read ``$Z$ \emph{follows} $N$ in $\alpha$'', is defined by
recursion on $N$. If $\alpha$ is $\dead$, it means $Z=N$. If $\alpha$ is a word, it is given by the following table, where
walks are in $\alpha$ unless otherwise stated.
\begin{tablehere}[1.2]
\begin{tabular}{@{}l@{\qquad}l@{}}
\toprule
$N$ & $\fol\alpha ZN$ means\\
\midrule
a variable or constant $a$ & $Z\walks a$\\
$\lambda x.N'$ & $Z\walks\lambda x.T$ and $\fol\eps T{N'}$\\
$\pi_iN'$ & $Z\walks\pi_iT$ and $\fol{i\alpha}T{N'}$\\
$\pi N'$, unapplied & $Z\walks\pi T$ and $\fol\eps T{N'}$\\
$FR$, with $F$ not special & $Z\walks T_1T_2$, $\fol\eps{T_1}F$ and $\fol\eps{T_2}R$\\
$\pi PQ$ & $Z\walks\pi Z_1Z_2$ \emph{in $\eps$}, $\fol{\alpha'}{Z_1}P$ and $\fol{\alpha''}{Z_2}Q$\\
\addlinespace
$\cp XY\gamma$, with $\alpha\equiv\gamma$ & $\fol{\gamma0}ZX$ and $\fol{\gamma1}ZY$\\
$\cp XY\gamma$, with $\gamma0\le\alpha$ & $\fol\alpha ZX$\\
$\cp XY\gamma$, with $\gamma1\le\alpha$ & $\fol\alpha ZY$\\
\bottomrule
\end{tabular}
\end{tablehere}
Here $\alpha'$ and $\alpha''$ are the labels that $P$ and $Q$ have when $\pi PQ$ is in $\alpha$. In the remaining cases for $\cp XY\gamma$ the relation does not hold.
\end{definition}

The same $Z$ follows both copies, and a pair is followed from the first pair of $Z$, whatever the label is. In the
example of the introduction, $M\equiv\pi(\pi_0X)(\pi_1Y)$ is itself a pair. In label $0$ it follows $\pi a(Ib)$, because
$\pi_0X\walk a$ and $\pi_1Y=Ib$, and in label $1$ it follows $\pi(Ia)b$, because $\pi_0X=Ia$ and $\pi_1Y\walk b$. So
$\fol\eps MK$.

\begin{lemma}\label{lem:folbasic}
Following implies equality, and it is preserved when the label is raised:
\begin{enumerate}
\item If $\fol\alpha ZN$, then $Z=N$.
\item If $\fol\alpha ZN$ and $\alpha\le\delta$, then $\fol\delta ZN$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Induction on $N$, with Lemma~\ref{lem:walk}(1). For $\cp XY\gamma$ use coherence. (2) If $\delta$ is $\dead$, this is (1).
Otherwise use induction on $N$ and Lemma~\ref{lem:walk}(2). In a pair one component may die, and then we use (1). For
$\cp{X_0}{X_1}\gamma$ with $\alpha\equiv\gamma$ and $\gamma i\le\delta$, the induction hypothesis takes
$\fol{\gamma i}Z{X_i}$ to $\fol\delta Z{X_i}$.
\end{proof}

\begin{lemma}[Backwards]\label{lem:back}
If $Z\walks Z'$ in $\alpha$ and $\fol\alpha{Z'}N$, then $\fol\alpha ZN$.
\end{lemma}
\begin{proof}
Induction on $N$. If $N$ is neither a pair nor of the form $\cp XY\gamma$, the walk is extended. For $\cp XY\gamma$ apply the
induction hypothesis to the copies, with Lemma~\ref{lem:walk}(2). Let $N\equiv\pi PQ$. By induction on the length of the walk
it suffices to consider one step $Z\walk Z'$.

If the step is also a step in $\eps$, the walk to the first pair is extended. If not, by Lemma~\ref{lem:walk}(5) it is \rul{l} or
\rul{r} at the root. Consider \rul{l}: $\alpha\equiv0\gamma$, $Z\equiv\pi Z_1Z_2$, $Z_1\walks\pi_0Z'$ in $\gamma$ and
$\pi_1Z'=Z_2$. Since $Z'$ follows $\pi PQ$ in $0\gamma$, we have $Z'\walks\pi Y_1Y_2$ in $\eps$, with $\fol\gamma{Y_1}P$ and
$Y_2=Q$. Hence, in $\gamma$,
\[
Z_1\;\walks\;\pi_0Z'\;\walks\;\pi_0(\pi Y_1Y_2)\;\walk\;Y_1 ,
\]
and $\fol\gamma{Z_1}P$ by the induction hypothesis for $P$. The component $Q$ is dead, and
$Z_2=\pi_1Z'=Y_2=Q$. As $Z$ is itself a pair, $\fol\alpha Z{\pi PQ}$ with zero steps. The case \rul{r} is symmetric.
\end{proof}

\begin{lemma}[Application]\label{lem:folapp}
If $\fol\eps{T_1}F$ and $\fol\eps{T_2}R$, then $\fol\alpha{T_1T_2}{FR}$ in every label $\alpha$, with $F$ special
or not.
\end{lemma}
\begin{proof}
If $\alpha$ is $\dead$, use Lemma~\ref{lem:folbasic}(1). Otherwise, if $F$ is not special, this is the row for $FR$, with zero
steps. If $F$ is $\pi_i$ or $\pi$, then $T_1\walks F$, so $T_1T_2\walks FT_2$ by Lemma~\ref{lem:walk}(4), and the label of
$T_2$ is raised by Lemma~\ref{lem:folbasic}(2). If $F\equiv\pi P$, then $T_1\walks\pi T$ with $\fol\eps TP$, and
$T_1T_2\walks\pi TT_2$ in $\eps$, which is a pair; the labels of $T$ and $T_2$ are raised by Lemma~\ref{lem:folbasic}(2).
\end{proof}

\begin{lemma}[Substitution]\label{lem:folsubst}
If $\fol\delta TA$ and $\fol\eps UR$, then $\fol\delta{T\sub{x}{U}}{A\sub{x}{R}}$.
\end{lemma}
\begin{proof}
Induction on $A$. Walks are closed under substitution by Lemma~\ref{lem:walk}(3). If $A\equiv x$, then $T\sub{x}{U}\walks U$, and $U$ follows $R$
in $\delta$ by Lemma~\ref{lem:folbasic}(2); use Lemma~\ref{lem:back}. If $A$ is an application, its function may become special; use
Lemmas~\ref{lem:folapp} and~\ref{lem:back}. In $\dead$, $=$ is closed under substitution. The other cases are immediate.
\end{proof}

Now we can show that $Z$ still follows $N$ when $N$ is reduced. The label $\delta$ of the step may be smaller than the
label $\alpha$ in which $Z$ follows $N$, because $Z$ may follow a copy in a label larger than its own.

\begin{lemma}[Following is preserved]\label{lem:folstep}
Let $\fol\alpha ZN$ and $\delta\le\alpha$. If $N\toc N'$ or $N\can N'$ in $\delta$, then $\fol\alpha Z{N'}$. The same holds if
$N\sim N'$ in $\alpha$.
\end{lemma}
\begin{proof}
If $\alpha$ is $\dead$, use $N=N'$. Suppose first that the step is inside $N$, and argue by induction on $N$. Then $Z$, or a part of a term reached from it, follows the part of $N$ where the step occurs. Its label is at least that of the
step, by Lemma~\ref{lem:labels}(1) or, for copies, by the last two rows of the definition. So we apply
the induction hypothesis to that part. If the step is in a copy that $Z$ does not have to follow, there is nothing to prove. If
the part is the function of an application, it may become special, and we use Lemmas~\ref{lem:folapp} and~\ref{lem:back}. There remain
the steps at the root. In each case we find a walk from $Z$ to a term that follows $N'$, and conclude by Lemma~\ref{lem:back}.
\begin{itemize}
\item $(\beta)$, $N\equiv(\lambda x.A)R$. Since $Z$ follows $N$, it walks to some $T_1T_2$, and $T_1$ walks in $\eps$ to some $\lambda x.T$, where
$\fol\eps TA$ and $\fol\eps{T_2}R$. Hence $Z\walks T\sub{x}{T_2}$. This term follows $A\sub{x}{R}$ in $\eps$ by Lemma~\ref{lem:folsubst},
and in $\alpha$ by Lemma~\ref{lem:folbasic}(2).
\item $(\pi_0)$, $N\equiv\pi_0(\pi PQ)$. Here $Z$ walks to some $\pi_0T$, and $T$ walks in $\eps$ to a pair $\pi T_1T_2$ with
$\fol\alpha{T_1}P$. Hence $Z\walks T_1$. The case $(\pi_1)$ is similar.
\item \rul{l}, $N\equiv\pi(\pi_0X)Q$, $\alpha\equiv0\gamma$ and $\pi_1X=Q$. Here $Z$ walks in $\eps$ to a pair $\pi Z_1Z_2$ with $Z_2=Q$, and
$Z_1$ walks in $\gamma$ to some $\pi_0Y$ with $\fol{0\gamma}YX$. By Lemma~\ref{lem:folbasic}(1), $Y=X$. So
$\pi_1Y=\pi_1X=Q=Z_2$, and $\pi Z_1Z_2\walk Y$ in $\alpha$ by \rul{l}. The case \rul{r} is symmetric.
\item $\topp$, $N'\equiv\cp NN\delta$. If $\alpha\equiv\delta$, Lemma~\ref{lem:folbasic}(2) gives $\fol{\delta0}ZN$ and
$\fol{\delta1}ZN$, with the same $Z$. If $\delta i\le\alpha$, the definition only asks for $\fol\alpha ZN$.
\item \rul{can}, $N\equiv\cp{X_0}{X_1}\gamma$, with $\gamma i\le\delta\le\alpha$. This is a row of the definition.
\item \rul{val}, $N\equiv FR$ and $N'\equiv VR$. Here $Z$ walks to some $T_1T_2$ with $\fol\eps{T_1}F$ and $\fol\eps{T_2}R$. Go down through
the copies $0$ of $F$. As we start from $\eps$, the labels are always words of zeros, and in the end $\fol{0^k}{T_1}V$. So
$T_1\walks V'$ in $0^k$, where $V'$ has the shape of $V$ and its parts follow those of $V$ in $\eps$. Hence
$\fol\eps{V'}V$, with zero steps. Now $T_1T_2\walks V'T_2$ by Lemma~\ref{lem:walk}(4), and $V'T_2$ follows $VR$ by Lemma~\ref{lem:folapp}.
\end{itemize}
Finally, $\sim$ changes only dead positions, which are compared by $=$.
\end{proof}

\begin{lemma}\label{lem:folreduct}
If $M$ is a term and $M\redc K$ in $\alpha$, then $\fol\alpha MK$.
\end{lemma}
\begin{proof}
First, $\fol\alpha MM$ by induction on $M$, with Lemma~\ref{lem:folapp} for applications. Then use Lemma~\ref{lem:folstep}
for each step.
\end{proof}

\section{Reading a term from a common reduct}\label{sec:read}

Let $A$ and $B$ be equal terms. By Theorem~\ref{thm:copies} they have a common reduct $K$, and by Lemma~\ref{lem:folreduct} both
follow it. We now define a term $\rd(K)$ to which every term that follows $K$ reduces. As in the introduction, the first component
of a pair is read from the copies whose label begins with $0$, and the second from those whose label begins with $1$. In this section labels are words.

\subsection*{Clean pre-terms}
The \emph{leaves} of a pre-term are what remains when the copies at its root are undone. The leaves of $\cp XY\gamma$ are
those of $X$, in $\gamma0$, and those of $Y$, in $\gamma1$; if $N$ is not of the form $\cp XY\gamma$, its only leaf is $N$.

In a live $\pi_iN$, all the leaves of $N$ have labels that begin with the same $i$. If they were all pairs, one of the two
components could not be read. We therefore contract projections of pairs first.

\begin{definition}
$K$ is \emph{clean} in $\alpha$ if it is canonical in $\alpha$ and, for every live $\pi_iN$ in it, no leaf of $N$ is a pair.
\end{definition}

\begin{lemma}\label{lem:clean}
If $K_0$ is canonical in $\alpha$, there is a $K$, clean in $\alpha$, with $K_0\redc K$ in $\alpha$.
\end{lemma}
\begin{proof}
Define a weight $w$ by
\[
\begin{aligned}
w(x)=w(\pi)&=1, &\qquad w(FR)&=w(F)\,w(R),\\
w(\pi_0)=w(\pi_1)&=2, &\qquad w(\cp XY\gamma)&=w(X)+w(Y)+1,\\
w(\lambda x.A)&=w(A)+1.
\end{aligned}
\]
It is at least $1$ and strictly increasing in each part of $\lambda x.A$, $FR$ and
$\cp XY\gamma$, and cancellation decreases it. Dead positions are counted too, so in this proof steps are taken literally, not up to~$\sim$.

If $K_0$ is not clean, some live $\pi_iN$ in it, in label $\delta$, has a leaf of $N$ that is a pair. If $N\equiv\pi PQ$, we
contract $\pi_i(\pi PQ)$ to a component, and the weight of this part decreases from $2w(P)w(Q)$ to $w(P)$ or $w(Q)$. If
$N$ is of the form $\cp XY\gamma$, then $\gamma\equiv i\delta$, and we move the projection into the copies, by $\topp$ and
then \rul{can} twice:
\[
\pi_i\cp XY{i\delta}\;\topp\;\cp{\pi_i\cp XY{i\delta}}{\pi_i\cp XY{i\delta}}{\delta}\;\cans\;
\cp{\pi_iX}{\pi_iY}{\delta}.
\]
The weight decreases from $2(w(X)+w(Y)+1)$ to $2w(X)+2w(Y)+1$. In both cases we then cancel until no step $\can$ is possible. The result is canonical by
Lemma~\ref{lem:keepcanon}, and its weight is smaller than that of $K_0$. Repeat.
\end{proof}

\subsection*{Bundles}
Suppose that $K$ is clean in $\eps$ and that all its leaves are pairs. If there are several, each of them has a dead component, so we read them together. Their labels are the leaves of a finite binary tree. Such a set $D$ of words is called a \emph{complete code}: $D=\{\eps\}$, or
$D=0D_0\cup1D_1$ with $D_0,D_1$ complete codes. A \emph{bundle} is a family $H=(X_\delta)_{\delta\in D}$, where $D$ is a complete code and each
$X_\delta$ is a pre-term, clean in $\delta$ and not of the form $\cp XY\gamma$. The leaves of a pre-term that is clean in $\eps$ form a bundle, because
the index of each $\cp XY\gamma$ at its root is its label. More generally, if $K$ is clean in $\alpha$, each leaf is clean in its label, and
these labels, with the prefix $\alpha$ removed, form a complete code.

Let $H$ be a bundle with $D=0D_0\cup1D_1$, all of whose elements are pairs $X_\delta\equiv\pi P_\delta Q_\delta$. It gives two bundles, one for each
component. The bundle $H^0$ consists of the leaves of $P_{0\delta}$ in $\delta$, for all $\delta\in D_0$, and $H^1$ of the
leaves of $Q_{1\delta}$ in $\delta$, for all $\delta\in D_1$; each leaf is indexed by its own label. The new codes are complete, because a tree is
attached to each leaf of a tree. The elements are clean: if $\pi PQ$ is clean in $0\delta$, then $P$ is live
in $\delta$ and clean there, and so are its leaves; similarly for $Q$ in $1\delta$.

In the example of the introduction, $H$ has the elements $\pi a(Ib)$ in $0$ and $\pi(Ia)b$ in $1$. Then $H^0$ has the only element $a$, and $H^1$ the
only element $b$, both in $\eps$.

\subsection*{The reading}
A clean $K$ is \emph{readable} in $\alpha$ if $\alpha\equiv\eps$ or some leaf of $K$ is not a pair. We define a term $\rd(K)$
for each clean and readable $K$, and $\rd(H)$ for each bundle $H$. If $K$ is not of the form $\cp XY\gamma$, then
\[
\begin{aligned}
\rd(a)&\equiv a, &\qquad \rd(\pi_iN)&\equiv\pi_i\,\rd(N),\\
\rd(\lambda x.N)&\equiv\lambda x.\rd(N), &\qquad \rd(\pi N)&\equiv\pi\,\rd(N),\\
\rd(FR)&\equiv\rd(F)\,\rd(R), &\qquad \rd(\pi PQ)&\equiv\pi\,\rd(P)\,\rd(Q),
\end{aligned}
\]
where $a$ is a variable or constant and $F$ is not special.
If $K$ is of the form $\cp XY\gamma$ and some leaf is not a pair, $\rd(K)$ is the reading of the first such leaf, from left
to right. If all leaves are pairs, $\rd(K)$ is the reading of the bundle of its leaves.

For a bundle $H$, if some element is not a pair, $\rd(H)$ is the reading of the first such element, in the lexicographic order of
the labels. If $H$ has only one element, which is then in $\eps$, $\rd(H)$ is its reading. Otherwise
\[
\rd(H)\equiv\pi\,\rd(H^0)\,\rd(H^1).
\]
In the example, $\rd(K)\equiv\pi ab$.

This recursion terminates. Let $|K|$ be the number of nodes of $K$, copies included. The measure is $2|K|$ for $K$ and
$1+2\sum_\delta|X_\delta|$ for a bundle. It decreases: if $K$ is of the form $\cp XY\gamma$, the sizes of its leaves add up to
at most $|K|-1$; and passing from $H$ to $H^0$ or $H^1$ removes at least the root of each pair. The recursion is applied only to readable pre-terms: a leaf that is not a pair is readable, in a live clean $\pi_iN$ no leaf of $N$ is a pair, and all the other parts that are read are in
$\eps$. In particular, a pair is read only in $\eps$.

\begin{lemma}\label{lem:read}
The reading is a reduct of every term that follows:
\begin{enumerate}
\item If $K$ is clean and readable in $\alpha$ and $\fol\alpha ZK$, then $Z\red \rd(K)$.
\item If $H=(X_\delta)_{\delta\in D}$ is a bundle and $\fol\delta Z{X_\delta}$ for all $\delta\in D$, with the same $Z$, then
$Z\red \rd(H)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Both at once, by induction on the measure above.

(1) If $K$ is not of the form $\cp XY\gamma$, the definition of $\fsym$ and Lemma~\ref{lem:walk}(1) give a reduction from
$Z$ to a term with the shape of $K$ whose parts follow those of $K$. Apply the induction hypothesis to them. A pair occurs
only with $\alpha\equiv\eps$, and then its two components are in $\eps$. If $K$ is of the form $\cp XY\gamma$, the index of all
copies at its root is their label. Going down by the row $\alpha\equiv\gamma$, we see that $Z$ follows all leaves, each in
its label. If some leaf is not a pair, apply the induction hypothesis to the first such leaf. If all are pairs, then
$\alpha\equiv\eps$, and we apply (2).

(2) If some $X_\delta$ is not a pair, or if there is only one, apply (1) to the element that is read. Otherwise
$X_\delta\equiv\pi P_\delta Q_\delta$ for all $\delta\in D$, and each $\fol\delta Z{X_\delta}$ gives a walk in $\eps$ from $Z$ to a pair whose
components follow $P_\delta$ and $Q_\delta$. By Lemma~\ref{lem:unique} it is always the same pair $\pi Z_1Z_2$. So $Z_1$ follows $P_{0\delta}$ in $\delta$ for
all $\delta\in D_0$, and hence every element of $H^0$ in its label. Likewise $Z_2$ follows every element of $H^1$. By the
induction hypothesis,
\[
Z\red\pi Z_1Z_2\red\pi\,\rd(H^0)\,\rd(H^1)\equiv \rd(H).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $A$ and $B$ be equal terms. By Theorem~\ref{thm:copies} and Lemma~\ref{lem:clean} there is a $K$, clean in $\eps$, with
$A\redc K$ and $B\redc K$. By Lemma~\ref{lem:folreduct}, $\fol\eps AK$ and $\fol\eps BK$. By Lemma~\ref{lem:read}(1),
$A\red \rd(K)$ and $B\red \rd(K)$. If $M\red A$ and $M\red B$, then $A=M=B$, so $\lpc$ is confluent.
\end{proof}

\section{Cancellation has a unique result}\label{sec:cancel}

The rest of the paper proves Theorem~\ref{thm:copies} and Lemma~\ref{lem:keepcanon}. We first show that the order in which copies are cancelled does not
matter. For this we need a weaker notion than that of a canonical pre-term, which is preserved by all the rules.

\begin{definition}
A pre-term is \emph{legal} in $\delta$ if every live $\cp XY\gamma$ in it has a label $\ge\gamma$.
\end{definition}

So a canonical pre-term is legal.

\begin{lemma}[Legality]\label{lem:legal}
Legal pre-terms remain legal under the operations that we use:
\begin{enumerate}
\item If $A$ is legal in $\delta$ and $\delta\le\delta'$, then $A$ is legal in $\delta'$.
\item If $A$ is legal in $\delta$ and $R$ in $\eps$, then $A\sub{x}{R}$ is legal in $\delta$. If $F$ and $R$ are
legal in $\eps$, then $FR$ is legal in every label.
\item $\topi$, $\topp$ and $\can$ preserve legality.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) and (2) follow from Lemma~\ref{lem:labels}. For (3) we check that no part that survives gets a smaller
label. If a step makes a function special, this is Lemma~\ref{lem:labels}(2). In rule $(\beta)$, performed in
$\delta$, body and argument go from $\eps$ to something larger. In $\pi_0(\pi PQ)$ in $\delta$ the pair is in
$0\delta$, so $P$ was already in $\delta$. In \rul{l}, performed in $0\gamma$, $\pi_0X$ is in $\gamma$ and $X$ in
$0\gamma$, which is the label of the result. Rules $(\pi_1)$ and \rul{r} are symmetric. In $\topp$ the copies are in $\delta0$ and
$\delta1$. In \rul{can}, $\gamma i\le\delta$. In \rul{val} the label of $V$ does decrease, from a word of zeros to
$\eps$; but $V$ is not of the form $\cp XY\gamma$, and the parts of a value are in $\eps$ whatever its label, so
they can only be raised.
\end{proof}

\begin{lemma}\label{lem:cancelbasic}
Cancellation has the following properties:
\begin{enumerate}
\item Cancellation decreases the number of live nodes, and $\sim$ does not change it. (A special part counts
as live if the application in which it occurs is live.)
\item A step $\can$ in $\delta$ is, in any $\delta'\ge\delta$, a step $\can$ or an instance of $\sim$.
\item If $A\can A'$ in $\delta$, then, in $\delta$, $A\sub{x}{R}\can A'\sub{x}{R}$ or $A\sub{x}{R}\sim A'\sub{x}{R}$. If $R\can R'$ in $\eps$, then
$A\sub{x}{R}\cans A''\sim A\sub{x}{R'}$ for some $A''$.
\item $\can$, $\topi$ and $\topp$ respect $\sim$: if $A\sim B$ and $A$ goes to $A'$ by one step, then $B$ goes by the same rule to
some $B'$ with $B'\sim A'$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) In \rul{can}, the node of the copies and one copy disappear. In \rul{val}, $\hz(F)$ is smaller than $F$. What
remains does not get a smaller label, except the root of $V$, which was live already.

(2) The position is raised or dies, and both rules remain applicable when the label is raised.

(3) Copies and values keep their shape under substitution. If the substitution makes a function special, the
position of the step is raised or dies by Lemma~\ref{lem:labels}(2), and we use (2). For example, in
$(xa)Q$ in label $0$, putting $\pi$ for $x$ makes $Q$ dead. For the second statement, use (2) at each occurrence of
$x$.

(4) $\sim$ preserves the shape of what is live. In \rul{can}, the copy that remains is raised from $\gamma i$ to
$\delta$. In \rul{l}, passing from $A$ to $B$ replaces $X$ by some $X'=X$ and $Y$ by some $Y'=Y$, so
$\pi_1X'=\pi_1X=Y=Y'$; \rul{r} is similar. For $(\beta)$ and $\topp$ we use that $\sim$ is preserved by
substitution and when labels are raised.
\end{proof}

\begin{lemma}\label{lem:cancellocal}
Let $A$ be legal in $\delta$. If $A\can B$ and $A\can C$ in $\delta$, then $B$ and $C$ can be joined, up to
$\sim$, by at most one step $\can$ from each.
\end{lemma}
\begin{proof}
Two steps at disjoint positions can be done one after the other; if one makes a function special, the other
may be raised or die, and we use Lemma~\ref{lem:cancelbasic}(2). The remaining cases are the following.
\begin{itemize}
\item \emph{\rul{can} and \rul{can} at the same node.} Both choose the same copy, since $\gamma0$ and
$\gamma1$ are not both prefixes of $\delta$.
\item \emph{\rul{can} at $\cp{A_0}{A_1}\gamma$ and a step inside it.} If the step is in the copy that remains, it is
repeated in the larger label (Lemma~\ref{lem:cancelbasic}(2)). If it is in the other one, it disappears.
\item \emph{\rul{val} at $FR$ and a step in $F$.} $F$ is legal in $\eps$. Hence on the path that takes copy $0$ from
the root of $F$ all labels are words of zeros, and \rul{can} can only choose copy $0$ there. So the step leaves
$\hz(F)$ unchanged, or it is a step inside the value $V\equiv\hz(F)$. The parts of $V$ are in $\eps$, so the
latter step can also be done in $VR$; if $V$ is special its part is raised, and we use
Lemma~\ref{lem:cancelbasic}(2).
\item \emph{\rul{val} at $FR$ and a step in $R$.} The step is done in $R$ after \rul{val}, perhaps in a larger label
(Lemma~\ref{lem:cancelbasic}(2)).\qedhere
\end{itemize}
\end{proof}

\begin{lemma}\label{lem:cancelnf}
If $A$ is legal in $\delta$, it has in $\delta$ a cancelled form $\cf A$, which is canonical and unique up to
$\sim$. If $A\cans B$ in $\delta$, then $\cf A\sim\cf B$.
\end{lemma}
\begin{proof}
Cancellation terminates by Lemma~\ref{lem:cancelbasic}(1). By Lemmas~\ref{lem:cancellocal}
and~\ref{lem:cancelbasic}(4), induction on the number of live nodes gives confluence of $\can$ up to $\sim$. It
remains to see that a legal pre-term without redexes of $\can$ is canonical. If $\cp XY\gamma$ is live in label
$\sigma$, then $\gamma\le\sigma$. If $\gamma\not\equiv\sigma$, then $\gamma0\le\sigma$ or $\gamma1\le\sigma$, and
\rul{can} applies.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:keepcanon}]
$A'$ is legal by Lemma~\ref{lem:legal}(3). The result of cancelling it is canonical by Lemma~\ref{lem:cancelnf}.
\end{proof}

When necessary we say in which label $\cf A$ is taken. By Lemma~\ref{lem:cancelbasic}(2) and (3), we may cancel
before or after raising the label, substituting, or putting into a context. For example, if $\cf A$ is taken in $\delta$ and
$\delta\le\delta'$, then $A\cans\cf A$ also in $\delta'$, so that $A$ and $\cf A$ have the same cancelled form in $\delta'$.

\section{Steps and cancellation}\label{sec:half}

Now we compare a step $\toc$ before and after cancellation. The step may disappear, because the copy in which it was made is
cancelled, and the result may need further cancellation. The following notion allows for both.

\begin{definition}
$A\half B$ in $\delta$ (a \emph{half step}) means: there is $Q$ such that $A$ goes to $Q$ by at most one step $\toc$,
and $B\cans Q$, all up to $\sim$.
\end{definition}

A context $C$ has a hole; the label of the hole is computed by putting a variable in it. In $C[A]$ the hole may be
the function part of an application and $A$ may be special. The context is \emph{legal} in $\delta$ if it is legal
with a variable in the hole. When we write $C[A]$ we assume that it is coherent; if $A=B$, then $C[B]$ is also coherent.

\begin{lemma}\label{lem:half}
Let $A\toc B$ in $\alpha$.
\begin{enumerate}
\item If $\alpha\le\delta$, then $A\half B$ in $\delta$.
\item If $C$ is a context with root in $\delta$ and hole in $\alpha$, then $C[A]\half C[B]$ in $\delta$. The same
holds if we only assume $A\half B$ in $\alpha$.
\item If $R\toc R'$ in $\eps$, then $FR\half FR'$ in every label, with $F$ special or not.
\item If moreover $A\can A'$ in $\alpha$, then $A'\half B$ in $\alpha$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) If the position dies, $A\sim B$. Otherwise $(\beta)$, $(\pi_0)$ and $(\pi_1)$ are always allowed, and the condition that
the label begins with $0$, or with $1$, is preserved when a nonempty word is extended. For $\topp$, if the position goes
from $\sigma$ to $\sigma i\sigma'$, then $\cp XX\sigma\can X$ there, and $A\half B$ with no step from $A$.

(2) Induction on $C$. The only case to consider is when the hole is the function part of $FR$ and $A$ is special. If
the step is inside $A\equiv\pi X$, then $X$ is raised and we use (1). If it is $\topp$ at the root of $A$, then
$\cp AA\eps R\can AR$ by \rul{val}, and no step from $AR$ is needed. No other rule has a special redex. For the last
statement, let $A$ go to $Q$ with $B\cans Q$. Then $C[A]\half C[Q]$ and $C[B]\cans C[Q]$; as $\can$ also
passes to contexts, up to $\sim$, the common target of $C[A]\half C[Q]$ serves for $C[A]\half C[B]$.

(3) If $F$ is not special, this is (2). If it is, $R$ is raised or dies; (1) gives $R\half R'$ in its new label, and
(2) takes this to $FR$.

(4) Compare the two positions in the smallest subterm containing both; (2) takes the result to the whole
pre-term.
\begin{itemize}
\item \emph{Disjoint positions.} Do one step after the other. If one of them makes a function special and the other is
in its argument, the latter is raised, and we use (3) for $\toc$ and Lemma~\ref{lem:cancelbasic}(2) for $\can$.
\item \emph{$\toc$ is inside copies that \rul{can} cancels.} In the copy that remains, use (1). In the other
copy, no step is needed.
\item \emph{$\toc$ is inside $FR$, to which \rul{val} is applied.} If it is in $R$, use (3). If it is in $F$, it is not
$\topp$ at the root of $F$, because $F$ is already of the form $\cp XY\gamma$. The zero leaf is still a value. Either it does not change (this includes
the case where it is duplicated, as $\hz(\cp VV\sigma)\equiv V$), and no step is needed; or it makes a step inside,
$V\toc V'$, which is also a step in $\eps$, and (2) gives $VR\half V'R$.
\end{itemize}
There remains the case where $\can$ is inside the redex of $\toc$. In $(\beta)$, cancelling in $A$ or in $R$ makes
$A\sub{x}{R}$ cancel, by Lemma~\ref{lem:cancelbasic}(3). In $(\pi_0)$ on $\pi PQ$, only a cancellation in $P$ counts, as
$Q$ is dead, and $P$ is in the same label before and after; $(\pi_1)$ is similar. In \rul{l}, only a cancellation in
$X$ counts, and the condition $\pi_1X=Y$ still holds, because cancellation is contained in $=$; \rul{r} is similar.

In $\topp$, if $A\can A'$, then $\cp AA\delta\cans\cp{A'}{A'}\delta$ by Lemma~\ref{lem:cancelbasic}(2). The step was not
\rul{can} at the root of $A$, which is not of the form $\cp XY\gamma$, so neither is $A'$, and
$A'\topp\cp{A'}{A'}\delta$. In a larger context $A'$ may have become a special part, where $\topp$ is not allowed; this case is
covered by (2).
\end{proof}

\begin{definition}
Between canonical pre-terms in $\alpha$, the \emph{labelled step} $A\tol B$ means that $A\toc B'$ and
$B\sim\cf{B'}$ for some $B'$: one step, followed by complete cancellation. The relation $\redl$ is the reflexive and transitive closure of
$\tol$ and $\sim$, and $\eql$ is the equivalence relation they generate.
\end{definition}

\begin{lemma}\label{lem:project}
Steps are compatible with cancellation:
\begin{enumerate}
\item If $A$ is legal in $\alpha$ and $A\toc B$ in $\alpha$, then $\cf A\redl\cf B$ in $\alpha$.
\item If $C$ is a legal context with root in $\delta$ and hole in $\alpha$, and $A\redl B$ in $\alpha$, then
$\cf{C[A]}\redl\cf{C[B]}$ in $\delta$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) If $A\half B$ and $A\can A'$, then $A'\half B$. Indeed, let $A$ go to $Q$ by at most one step, with $B\cans Q$. Lemma~\ref{lem:half}(4),
or Lemma~\ref{lem:cancelbasic}(4) if there is no step, gives $A'\half Q$. So $A'$ goes to some $Q'$ by at most one step, and $B\cans Q\cans Q'$. Applying this along
$A\cans\cf A$ we get $\cf A\half B$. That is,
$\cf A$ goes to some $Q$ by at most one step and $B\cans Q$. By Lemma~\ref{lem:cancelnf}, $\cf Q\sim\cf B$.

(2) It suffices to consider one step $A\toc B'$ with $B\sim\cf{B'}$. By Lemma~\ref{lem:half}(2), $C[A]$ goes to some $Q$ by at most one
step and $C[B']\cans Q$. By (1), $\cf{C[A]}\redl\cf Q$, and $\cf Q\sim\cf{C[B']}\sim\cf{C[B]}$.
\end{proof}

\section{The calculus with copies is confluent}\label{sec:confl}

We prove confluence with a parallel step in the style of Tait and Martin-L\"of. Its clause for duplication lets the two copies
proceed independently.

\begin{definition}\label{def:par}
The \emph{parallel step} $A\ppar nB$ in $\delta$, for $A$ canonical in $\delta$, is defined by the clauses below. The number $n$ bounds the height of
the derivation: if the relation holds for $n$, it holds for $n+1$. Premises have height $n$ and the conclusion
$n+1$, except in (1).
\begin{enumerate}
\item In $\dead$: $A\ppar nB$ if $A=B$, for all $n$. For a variable or constant $a$: $a\ppar na$, for all $n$.
\item \emph{Congruences}: for $\lambda x.A$, $\pi_iA$, $\pi PQ$, unapplied $\pi P$, and $\cp AB\delta$, with each part in its label
from the table.
\item \emph{Application}, $F$ not special: if $F\pr F'$ and $R\pr R'$ in $\eps$, then $FR\pr\cf{(F'R')}$.
\item $(\beta)$: if $A\pr A'$ and $R\pr R'$ in $\eps$, then $(\lambda x.A)R\pr\cf{(A'\sub{x}{R'})}$.
\item $(\pi_0)$: if $P\pr P'$ in $\delta$, then $\pi_0(\pi PQ)\pr P'$. Similarly $(\pi_1)$.
\item \rul{l}: if $\delta$ begins with $0$, $X\pr X'$ in $\delta$ and $\pi_1X=Y$, then $\pi(\pi_0X)Y\pr X'$. Similarly
\rul{r}, if $\delta$ begins with $1$.
\item \rul{p}: if $A$ is not of the form $\cp XY\gamma$, $\cf A\pr N_0$ in $\delta0$ and $\cf A\pr N_1$ in $\delta1$, then
$A\pr\cp{N_0}{N_1}\delta$. (Each $\cf A$ is taken in its own label.)
\end{enumerate}
\end{definition}

The result is always canonical, and the relation respects
$\sim$ without changing the height. For legal pre-terms we let $A\ppar nB$ mean $\cf A\ppar n\cf B$. We write $\pr$ when the
height is irrelevant.

\begin{lemma}[Raising the label costs no height]\label{lem:raise}
If $A\ppar nB$ in $\delta$ and $\delta\le\delta'$, then $A\ppar nB$ in $\delta'$.
\end{lemma}
\begin{proof}
Induction on $n$. If $\delta'$ is $\dead$, use $=$. Clauses (3) and (4) have their premises in $\eps$: these do not
change, and the result is cancelled further, in $\delta'$. In clauses (5) and (6) and in the congruences, apply the induction hypothesis to the
parts; a component that dies is related by $=$. There remains the case $\delta'\equiv\delta i\sigma$ where the step is
\rul{p} or the congruence of $\cp{A_0}{A_1}\delta$. In $\delta'$ the result $\cp{N_0}{N_1}\delta$ cancels to $N_i$. The
induction hypothesis, from $\delta i$ to $\delta i\sigma$, gives exactly the step to $N_i$, with height $n-1$
if the original one had height $n$.
\end{proof}

\begin{lemma}[Values remain values]\label{lem:value}
Let $A$ be canonical in $0^k$, let $V\equiv\hz(A)$ be a value, and let $A\ppar nB$ in $0^k$. Then $\hz(B)$ is a value of the
same shape, and $V$ goes to $\hz(B)$ by the congruence for that shape, with height at most $n$.
\end{lemma}
\begin{proof}
Induction on $n$. If $A$ is of the form $\cp XY\gamma$, the step is the congruence, and we apply the induction hypothesis to
copy $0$, which is in $0^k0$. If $A\equiv V$, the step is the congruence of the value, and there is nothing to prove, or it is \rul{p}. In
the latter case $V\pr N_0$ in $0^k0$ with smaller height. $V$ is canonical there too, and the
induction hypothesis gives the result for $\hz(N_0)\equiv\hz(\cp{N_0}{N_1}{0^k})$. A value is not a redex of
the other rules.
\end{proof}

\begin{lemma}[Application]\label{lem:app}
If $F\pr F'$ and $R\pr R'$ in $\eps$, then $FR\pr F'R'$ in every label $\delta$.
\end{lemma}
\begin{proof}
We may assume that $F,R,F',R'$ are canonical. If $\hz(F)$ is not a value, then $F$ is not special and \rul{val} does not
apply to $FR$: this is clause (3). If it is a value $V$, Lemma~\ref{lem:value} gives $V'\equiv\hz(F')$, with $V$ going
to $V'$ by congruence. Moreover $FR\cans VR$ and $F'R'\cans V'R'$. To see that $VR\pr V'R'$: if $V$ is an
abstraction, use clause (3); if it is $\pi_i$, $\pi$ or $\pi X$, use the congruence of $\pi_iR$, $\pi R$ or
$\pi XR$, after raising the labels of $X$ and $R$ by Lemma~\ref{lem:raise}.
\end{proof}

\begin{lemma}[Duplication]\label{lem:dup}
Let $\delta$ be a word. If $A$ is legal in $\delta$, $A\pr N_0$ in $\delta0$ and $A\pr N_1$ in $\delta1$, then $A\pr\cp{N_0}{N_1}\delta$ in
$\delta$.
\end{lemma}
\begin{proof}
If $\cf A$ is not of the form $\cp XY\gamma$, this is \rul{p}. If $\cf A\equiv\cp XY\delta$, it cancels to $X$ in $\delta0$ and to $Y$ in
$\delta1$, and this is the congruence.
\end{proof}

\begin{lemma}[Substitution]\label{lem:subst}
If $A\pr A'$ in $\delta$ and $R\pr R'$ in $\eps$, then $A\sub{x}{R}\pr A'\sub{x}{R'}$ in $\delta$.
\end{lemma}
\begin{proof}
Induction on the derivation of $A\pr A'$. If $A\equiv x$, raise $R\pr R'$ to $\delta$ by Lemma~\ref{lem:raise}. For
applications use Lemma~\ref{lem:app}, because the function may become special or a value. For \rul{p} use
Lemma~\ref{lem:dup}. In \rul{l} and \rul{r} the condition is an equality, which is closed under substitution. The other cases
are immediate, since cancelling before or after substituting gives the same result (Section~\ref{sec:cancel}).
\end{proof}

\begin{lemma}[Diamond]\label{lem:diamond}
If $A\ppar nB$ and $A\ppar mC$ in $\delta$, there is $D$ with $B\pr D$ and $C\pr D$ in $\delta$.
\end{lemma}
\begin{proof}
Induction on $n+m$. In $\dead$, take $D\equiv C$. Otherwise we may assume that $A$, $B$ and $C$ are canonical.

\emph{Case 1: one of the steps is \rul{p}.} Say it is the first: $B\equiv\cp{N_0}{N_1}\delta$, with $A\pr N_i$ in $\delta i$ and
height $n-1$. In $\delta i$, $B$ cancels to $N_i$, so $A\pr B$ in $\delta i$ with height $n-1$. By
Lemma~\ref{lem:raise}, $A\ppar mC$ in $\delta i$, \emph{with the same $m$}. The induction hypothesis gives $D_i$
with $B\pr D_i$ and $C\pr D_i$ in $\delta i$. By Lemma~\ref{lem:dup}, $\cp{D_0}{D_1}\delta$ is as required.

The same argument works whenever we know that $A\pr B$ in $\delta0$ and in $\delta1$ with height less than $n$. We call this
the \emph{splitting argument}.

\smallskip
\emph{Case 2: both steps use the same clause, not \rul{p}.} Join the parts by the induction hypothesis. For
applications use also Lemma~\ref{lem:app}, and for $(\beta)$ Lemmas~\ref{lem:raise} and~\ref{lem:subst}.

\smallskip
\emph{Case 3: a congruence, or clause \textup{(3)}, against a contraction.} We omit symmetric cases. Rules \rul{l} and \rul{r} never
compete, as they need different labels. So there are three redexes to consider. The first step, of height $n$, is the congruence or clause~(3), and the second,
of height $m$, is the contraction.

\smallskip
\emph{The redex $\pi_0(\pi PQ)$.} The first step gives $\pi_0S$, with $\pi PQ\ppar{n-1}S$ in $0\delta$. The second gives $C$, with $P\ppar{m-1}C$ in $\delta$.
Consider how $S$ was obtained.
\begin{itemize}
\item By congruence: $S\equiv\pi P'Q'$ and $P\ppar{n-2}P'$ in $\delta$. Then $P'$ and $C$ are joined in some $D$, and $\pi_0(\pi P'Q')\pr D$.
\item By \rul{l}: $P\equiv\pi_0X$ and $X\ppar{n-2}S$ in $0\delta$. By congruence $P\ppar{n-1}\pi_0S$ in $\delta$. Join this step with $P\ppar{m-1}C$ by the
induction hypothesis.
\item By \rul{p}: then $\pi PQ\ppar{n-2}S$ in $0\delta0$ and in $0\delta1$. By congruence $\pi_0(\pi PQ)\ppar{n-1}\pi_0S$ in $\delta0$ and in $\delta1$. Apply the
splitting argument.
\end{itemize}

\emph{The redex $\pi(\pi_0X)Y$ of \rul{l}.} Its label is $0\gamma$, and $\pi_1X=Y$. The first step gives $\pi P'Y'$, with $\pi_0X\ppar{n-1}P'$ in $\gamma$ and
$Y=Y'$. The second gives $C$, with $X\ppar{m-1}C$ in $0\gamma$. Consider how $P'$ was obtained.
\begin{itemize}
\item By congruence: $P'\equiv\pi_0X'$ and $X\ppar{n-2}X'$ in $0\gamma$. Then $X'$ and $C$ are joined in some $D$. Since $\pi_1X'=\pi_1X$ and $Y'=Y$, the
condition of \rul{l} still holds, and $\pi(\pi_0X')Y'\pr D$.
\item By $(\pi_0)$: $X\equiv\pi ab$ and $a\ppar{n-2}P'$ in $\gamma$. Since $b=\pi_1X=Y'$, the congruence gives $X\ppar{n-1}\pi P'Y'$ in $0\gamma$. Join this step
with $X\ppar{m-1}C$ by the induction hypothesis.
\item By \rul{p}: then $\pi_0X\ppar{n-2}P'$ in $\gamma0$ and in $\gamma1$. By congruence $\pi(\pi_0X)Y\ppar{n-1}\pi P'Y'$ in $0\gamma0$ and in $0\gamma1$. Apply
the splitting argument.
\end{itemize}

\emph{The redex $(\lambda x.P)R$.} The first step gives $\cf{(F'R_1)}$, with $\lambda x.P\ppar{n-1}F'$ and $R\ppar{n-1}R_1$. The second gives
$\cf{(P_2\sub{x}{R_2})}$, with $P\ppar{m-1}P_2$ and $R\ppar{m-1}R_2$. By Lemma~\ref{lem:value}, $\hz(F')\equiv\lambda x.P_1$ with $P\ppar{n-2}P_1$.
By the induction hypothesis $P_1$ and $P_2$ are joined in some $D$, and $R_1$ and $R_2$ in some $S$, all in $\eps$. Clause~(4) gives
\[
F'R_1\;\cans\;(\lambda x.P_1)R_1\;\pr\;D\sub{x}{S}\quad\text{in $\delta$.}
\]
Moreover $P_2\pr D$ is raised to $\delta$ by Lemma~\ref{lem:raise}, so $P_2\sub{x}{R_2}\pr D\sub{x}{S}$ by Lemma~\ref{lem:subst}.
\end{proof}

\begin{lemma}\label{lem:between}
Between canonical pre-terms, ${\tol}\subseteq{\pr}\subseteq{\redl}$.
\end{lemma}
\begin{proof}
$\pr$ is reflexive, by induction on $A$, with Lemma~\ref{lem:app} for applications. Each rule is a clause of $\pr$ with
reflexive premises; inside a context, use the congruences and Lemma~\ref{lem:app}. This gives the first
inclusion. The second is by induction on the derivation. In the congruences and in clauses (3) and (4), first reduce the parts, by
Lemma~\ref{lem:project}(2) (in $FR$, first $R$ and then $F$, since $F$ may become special), and then make the
root step, if any, by Lemma~\ref{lem:project}(1). In clauses (5) and (6) make the root step first. In (7) also:
pass to the cancelled form of $\cp AA\delta$ and reduce in each copy.
\end{proof}

\begin{theorem}\label{thm:labconf}
If $A\eql B$ in $\alpha$, there is a canonical $K$ with $A\redl K$ and $B\redl K$ in $\alpha$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:diamond}, $\pr$ has the diamond property; by Lemma~\ref{lem:between}, it has the same reflexive and transitive closure as
$\tol$, up to $\sim$.
\end{proof}

\section{Equal terms are connected}\label{sec:embed}

It remains to connect equal terms in the calculus with copies. This is the point where duplication is needed.

\begin{lemma}\label{lem:embed}
If $M$ and $N$ are terms and $M=N$, then $M\eql N$ in $\eps$.
\end{lemma}
\begin{proof}
It suffices to consider one instance of an equation that generates $=$, in a context. Terms and contexts without copies are canonical in every label. So by
Lemma~\ref{lem:project}(2), applied to each step of a chain, it suffices to connect the two sides of the equation in the label $\delta$ of the hole. If the hole
is dead, they are related by $\sim$.

$(\beta)$, $(\pi_0)$ and $(\pi_1)$ are steps of $\topi$. There remains $S\equiv\pi(\pi_0M)(\pi_1M)$, which has to be connected with $M$. If $\delta$ begins with
$0$, then $S\topi M$ by \rul{l}; if it begins with $1$, by \rul{r}. If $\delta$ is $\eps$, neither rule is allowed at the root, and we duplicate first:
\[
S\;\topp\;\cp SS\eps\;\topi\;\cp MS\eps\;\topi\;\cp MM\eps
\qquad\text{and}\qquad
M\;\topp\;\cp MM\eps .
\]
Here \rul{l} is used in copy $0$, and then \rul{r} in copy $1$. The pre-terms with copies are canonical.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:copies}]
Let $A$ and $B$ be equal terms. By Lemma~\ref{lem:embed}, $A\eql B$ in $\eps$, and by Theorem~\ref{thm:labconf} there is a $K$, canonical in $\eps$, with
$A\redl K$ and $B\redl K$. A labelled step is a step $\toc$ followed by steps $\can$, up to $\sim$. Hence $A\redc K$ and $B\redc K$.
\end{proof}

\needspace{20\baselineskip}
\section{Formalization}\label{sec:lean}

Theorem~\ref{thm:main} is formalized in Lean~4 with Mathlib~\cite{Lean}, following the proof given here. The formal proof uses only the standard axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. The main statements are
the following, in the namespace \lean{SpLr}.
\begin{tablehere}[1.1]
\begin{tabular}{@{}l@{\qquad}l@{}}
\toprule
Statement & Lean declaration\\
\midrule
Theorem~\ref{thm:main} & \lean{confluence}, \lean{common_reduct}\\
Lemma~\ref{lem:unique} & \lean{Walk.pair_unique}\\
Lemma~\ref{lem:folreduct} & \lean{follows_of_lRed}\\
Lemma~\ref{lem:clean} & \lean{Normalization.exists_lNormal}\\
Lemma~\ref{lem:read} & \lean{readTerm_readBundle}\\
Lemma~\ref{lem:diamond} & \lean{LTm.P.diamond}\\
Theorem~\ref{thm:labconf} & \lean{LTm.confluence}\\
Lemma~\ref{lem:embed} & \lean{lEq_emb_of_conv}\\
\bottomrule
\end{tabular}
\end{tablehere}
\section*{Use of AI}

The proof was developed, and the Lean code and this paper were written, by Claude (Anthropic), under the direction of the author.


\begin{thebibliography}{9}

\bibitem{Klop80}
J.~W.~Klop, \emph{Combinatory reduction systems}, Mathematical Centre Tracts, vol.~127, Mathematisch Centrum, Amsterdam, 1980.

\bibitem{KV89}
J.~W.~Klop and R.~C.~de Vrijer, \emph{Unique normal forms for lambda calculus with surjective pairing}, Information and Computation
\textbf{80} (1989), no.~2, 97--113. \href{https://doi.org/10.1016/0890-5401(89)90014-X}{doi:10.1016/0890-5401(89)90014-X}.

\bibitem{Lean}
M.~Onofre Mart\'inez, \emph{Confluence of $\lambda\pi^{lr}$}, Lean~4 formalization, 2026.
\url{https://github.com/m-ow/cr-lambda-pi-lr}, commit \lean{b2bde21}.

\bibitem{dV87}
R.~C.~de Vrijer, \emph{Surjective pairing and strong normalization: two themes in lambda calculus}, Ph.D. thesis, Universiteit van
Amsterdam, 1987.

\bibitem{dV89}
R.~C.~de Vrijer, \emph{Extending the lambda calculus with surjective pairing is conservative}, Proceedings of the Fourth Annual Symposium
on Logic in Computer Science, IEEE Computer Society Press, 1989, pp.~204--215.
\href{https://doi.org/10.1109/LICS.1989.39175}{doi:10.1109/LICS.1989.39175}.

\end{thebibliography}
\end{document}